\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath, amssymb, amsthm, mathrsfs, mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!70!black,citecolor=green!50!black,urlcolor=blue!70!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Sp}{\mathcal{S}\mathrm{p}}
\newcommand{\Pic}{\mathrm{Pic}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\fsl}{\mathfrak{sl}}

\title[Continuous cohomology of the Morava stabilizer groups]{Continuous cohomology of the Morava stabilizer groups with finite-dimensional \(\Q_p\)-coefficients}

\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}

\author{Willian Goulart Gomes Velasco}
\address{UTFPR, Curitiba, Brazil}
\email{willianvelasco@utfpr.edu.br}


\begin{document}

\begin{abstract}
Let \(S_n\) be the strict Morava stabilizer group at height \(n\), realized as the group of units in the maximal order of the central division algebra \(D_n\) over \(\mathbb{Q}_p\), and let \(G_n^{\mathrm{fin}}=S_n\rtimes\operatorname{Gal}(\mathbb{F}_{p^n}/\mathbb{F}_p)\). The rational cohomology of \(S_n\) with trivial coefficients was computed by Barthel--Schlank--Stapleton--Weinstein. We extend the computation to arbitrary finite-dimensional continuous \(\mathbb{Q}_p\)-representations and to all open subgroups. Put \(D_n^0=[D_n,D_n]\), and for a representation \(V\) let \(N=d\rho(1)|_{V^{D_n^0}}\). For odd \(p\) with \(p>n+1\) and every finite-dimensional continuous \(\mathbb{Q}_p\)-representation \(V\) of \(S=S_n\) or \(G_n^{\mathrm{fin}}\), we prove a general coefficient formula expressing \(H^s_{\mathrm{cts}}(S;V)\) from \(H^s(D_n^0;\mathbb{Q}_p)\otimes_{\mathbb{Q}_p}V^S\) and \(H^{s-1}(D_n^0;\mathbb{Q}_p)\otimes_{\mathbb{Q}_p}(\operatorname{coker}N|_{V^{D_n^0}})^S\) (with \(H^{-1}=0\)). When \(N\) is semisimple, this reduces to \(H^s_{\mathrm{cts}}(S;V)\cong H^s_{\mathrm{cts}}(S;\mathbb{Q}_p)\otimes_{\mathbb{Q}_p}V^S\), naturally in \(V\), and the cup-product map is an isomorphism of graded modules. Every nontrivial irreducible finite-dimensional continuous \(\mathbb{Q}_p\)-representation of \(S\) is cohomologically acyclic. The same formulas hold for every open subgroup \(U\subseteq S\), with \(V^U\) in place of \(V^S\). We also prove a Lie-algebra central-operator formula, twisted Poincar\'e duality, the Poincar\'e duality algebra structure of \(H^*(S;\mathbb{Q}_p)\), and \(H^1(S_n;\mathbb{Z}_p)\cong H^1(G_n^{\mathrm{fin}};\mathbb{Z}_p)\cong\mathbb{Z}_p\). The method uses Lazard's comparison for \(p\)-adic analytic groups, Cartan's homotopy for inner automorphisms, Whitehead's theorem, and the Chevalley--Eilenberg calculation for \(\mathfrak{sl}_n\).
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

Let \(K(n)\) be Morava \(K\)-theory of height \(n\) at an odd prime \(p\), and let \(\Sp_{K(n)}\) be the \(K(n)\)-local stable category. The strict Morava stabilizer group is
\[
S_n=\mathcal O_{D_n}^{\times},
\]
where \(D_n\) is the central division algebra of degree \(n\) over \(\Q_p\), and the finite Galois extension is
\[
G_n^{\mathrm{fin}}=S_n\rtimes\Gal(\F_{p^n}/\F_p).
\]
The rational continuous cohomology of \(S_n\) and of the finite Morava stabilizer extension \(G_n^{\mathrm{fin}}\) with trivial coefficients was computed by Barthel--Schlank--Stapleton--Weinstein \cite{BSSWR}: it is an exterior \(\Q_p\)-algebra on classes in degrees \(1,3,\ldots,2n-1\) (see also the earlier Lie-algebra calculation cited there). The purpose of the present paper is not to reprove that trivial-coefficient statement, but to extend it to arbitrary finite-dimensional continuous \(\Q_p\)-representations and to all open subgroups, and to derive the resulting coefficient and duality theorems.

Let \(D_n^0=[D_n,D_n]\); it is the trace-zero subspace of dimension \(n^2-1\), hence a non-split \(\Q_p\)-form of \(\fsl_n\). For a finite-dimensional continuous representation \(V\) of \(S_n\), \(G_n^{\mathrm{fin}}\), or one of their open subgroups, let \(d\rho\) denote the differentiated Lie-algebra action, write
\[
V^{D_n^0}=\{v\in V:d\rho(x)v=0\ \text{for all }x\in D_n^0\},
\]
and put \(N=d\rho(1)\), where \(1\in D_n\) is the central identity element. Since \(D_n=\Q_p\cdot1\oplus D_n^0\), the operator \(N\) preserves \(V^{D_n^0}\).

Our main general result is the following coefficient formula.

\begin{theorem}[General coefficients]\label{thm:general-coeff-intro}
Assume \(p\) is odd and \(p>n+1\), and let \(S\) be either \(S_n\), \(G_n^{\mathrm{fin}}\), or an open subgroup of one of these groups. For every finite-dimensional continuous \(\Q_p\)-representation \(V\) of \(S\) and every \(s\ge0\),
\[
\begin{aligned}
H^s_{\mathrm{cts}}(S;V)\cong{}&
\bigl(H^s(D_n^0;\Q_p)\otimes_{\Q_p} V^S\bigr)\\
&\oplus
\bigl(H^{s-1}(D_n^0;\Q_p)\otimes_{\Q_p}
(\operatorname{coker}N|_{V^{D_n^0}})^S\bigr),
\end{aligned}
\]
where \(V^S\) denotes the \(S\)-invariants of \(V\), \(N=d\rho(1)\) is the action of \(1\in D_n\) on \(V^{D_n^0}\), and \(H^{-1}=0\).
\end{theorem}

If \(N\) is semisimple, the cokernel is canonically isomorphic to the kernel as an \(S\)-module, and we recover the invariant-coefficient formula.

\begin{theorem}[Invariant coefficients]\label{thm:invariant-coeff-intro}
Assume \(p\) is odd and \(p>n+1\), and let \(S\) be either \(S_n\), \(G_n^{\mathrm{fin}}\), or an open subgroup of one of these groups. Let \(V\) be a finite-dimensional continuous \(\Q_p\)-representation of \(S\) such that \(N=d\rho(1)|_{V^{D_n^0}}\) is semisimple (for example, this holds if \(V\) is completely reducible as a continuous \(S\)-module, or if the restriction of \(V\) to \(S\cap S_n\) extends to a rational algebraic representation of \(D_n^\times\)). Then for every \(s\ge0\),
\[
H^s_{\mathrm{cts}}(S;V)\cong H^s_{\mathrm{cts}}(S;\Q_p)\otimes_{\Q_p} V^S,
\]
naturally in \(V\). In particular, the cup-product map
\[
H^*(S;\Q_p)\otimes_{\Q_p} V^S\longrightarrow H^*(S;V)
\]
is an isomorphism of graded \(H^*(S;\Q_p)\)-modules.
\end{theorem}

For open subgroups one also has the following general form, without a semisimplicity hypothesis.

\begin{theorem}[Open subgroups and arbitrary coefficients]\label{thm:open-arbitrary-intro}
Assume \(p\) is odd and \(p>n+1\). Let \(U\) be an open subgroup of \(S_n\) or of \(G_n^{\mathrm{fin}}\), and let \(W\) be a finite-dimensional continuous \(\Q_p\)-representation of \(U\). Then, with \(N=d\rho(1)\) acting on \(W^{D_n^0}\),
\[
\begin{aligned}
H^s_{\mathrm{cts}}(U;W)\cong{}&
\bigl(H^s(D_n^0;\Q_p)\otimes_{\Q_p} W^U\bigr)\\
&\oplus
\bigl(H^{s-1}(D_n^0;\Q_p)\otimes_{\Q_p}
(\operatorname{coker}N|_{W^{D_n^0}})^U\bigr)
\qquad(s\ge0).
\end{aligned}
\]
If \(N|_{W^{D_n^0}}\) is semisimple, then
\[
H^s_{\mathrm{cts}}(U;W)\cong H^s_{\mathrm{cts}}(U;\Q_p)\otimes_{\Q_p} W^U
\cong H^s(D_n;\Q_p)\otimes_{\Q_p} W^U.
\]
If \(W=V|_U\) is the restriction of a representation of \(S_n\) or \(G_n^{\mathrm{fin}}\) with \(N|_{V^{D_n^0}}\) semisimple, then under these identifications the restriction map is induced by the inclusion \(V^S\subseteq V^U\).
\end{theorem}

The passage from trivial to arbitrary coefficients is governed by the Lie-algebra central operator. For a finite-dimensional \(D_n\)-module \(V\), let \(N=\rho(1)\) be the action of the central element \(1\in D_n\).

\begin{theorem}[Central-operator formula]\label{thm:central-intro}
Let \(V\) be a finite-dimensional \(D_n\)-module over \(\Q_p\). Then \(N\) preserves \(V^{D_n^0}\), and for every \(s\ge0\),
\[
\begin{aligned}
H^s(D_n;V)\cong{}&
\left(H^s(D_n^0;\Q_p)\otimes\ker N|_{V^{D_n^0}}\right)\\
&\oplus
\left(H^{s-1}(D_n^0;\Q_p)\otimes\operatorname{coker}N|_{V^{D_n^0}}\right).
\end{aligned}
\]
If additionally \(V\) is a continuous representation of \(S=S_n\) or \(G_n^{\mathrm{fin}}\) and \(N\) is semisimple (for instance, if \(V\) is completely reducible, or if its restriction to \(S\cap S_n\) extends to a rational algebraic representation of \(D_n^\times\)), then the formula simplifies to
\[
H^s(D_n;V)\cong H^s(D_n;\Q_p)\otimes V^{D_n},
\]
where \(V^{D_n}=\{v\in V: d\rho(x)v=0\ \text{for all }x\in D_n\}
=\ker N|_{V^{D_n^0}}\).
\end{theorem}

The semisimplicity hypothesis in the simplified formula cannot be omitted: continuous \(\Q_p\)-representations of compact \(p\)-adic analytic groups need not be completely reducible, and \(N\) can be nonzero nilpotent; see the counterexample in Section~\ref{sec:group}.

The trivial-coefficient computation is the special case \(V=\Q_p\):
\begin{theorem}[Trivial coefficients]\label{thm:untwisted-intro}
For \(n\ge2\) and every \(s\ge0\),
\[
H^s(D_n;\Q_p)\cong H^s(D_n^0;\Q_p)\oplus H^{s-1}(D_n^0;\Q_p).
\]
The Betti numbers of \(H^*(D_n^0;\Q_p)\) are those of
\(\Lambda(x_3,x_5,\dots,x_{2n-1})\), so that the Poincar\'e series of
\(H^*(D_n;\Q_p)\) is
\[
(1+t)\prod_{i=2}^{n}(1+t^{2i-1}).
\]
Under the hypotheses of Theorem~\ref{thm:general-coeff-intro}, the same computation holds for \(S_n\) and \(G_n^{\mathrm{fin}}\) \cite{BSSWR}.
\end{theorem}

We recover in particular the vanishing of twisted one-dimensional coefficients.

\begin{theorem}[Twisted characters]\label{thm:twisted-intro}
Let \(p\) be odd with \(p>n+1\), and let \(n\ge2\). For every nontrivial continuous character
\(\chi\colon S\to\Z_p^\times\), where \(S\) is either \(S_n\) or \(G_n^{\mathrm{fin}}\),
\[
H^s(S;\Q_p[\chi])=0\qquad\text{for all }s\ge0.
\]
\end{theorem}

We also obtain twisted Poincar\'e duality and the cohomology of all open subgroups.

\begin{theorem}[Poincar\'e duality and open subgroups]\label{thm:duality-intro}
Assume \(p\) is odd and \(p>n+1\), and let \(S\) be either \(S_n\) or \(G_n^{\mathrm{fin}}\).
\begin{enumerate}
\item For every finite-dimensional continuous \(\Q_p\)-representation \(V\) of \(S\),
\[
H^s(S;V)\cong H^{n^2-s}(S;V^\vee)^\vee\qquad(0\le s\le n^2),
\]
and \(H^s(S;V)=0\) for \(s>n^2\).
\item The cohomology algebra \(H^*(S;\Q_p)\) is a graded-commutative Poincar\'e duality algebra of formal dimension \(n^2\).
\item Every open subgroup \(U\subseteq S\) has the same rational cohomology as \(S\), and satisfies Poincar\'e duality of formal dimension \(n^2\) with trivial orientation character.
\end{enumerate}
\end{theorem}

Finally, we compute the integral first cohomology:
\begin{theorem}[Integral first cohomology]\label{thm:integral-intro}
Assume \(p\) is odd and \(p>n+1\). Then
\[
H^1_{\mathrm{cts}}(S_n;\Z_p)\cong H^1_{\mathrm{cts}}(G_n^{\mathrm{fin}};\Z_p)\cong\Z_p.
\]
\end{theorem}

\medskip

The paper is organized as follows. Section~\ref{sec:lie} describes the stabilizer Lie algebra. Section~\ref{sec:ce} computes Lie-algebra cohomology with central and arbitrary coefficients. Section~\ref{sec:inner} proves the triviality of inner automorphisms on cohomology. Section~\ref{sec:group} treats continuous cohomology of \(S_n\), \(G_n^{\mathrm{fin}}\), and all open subgroups, including arbitrary coefficients, duality, and the invariant-coefficient formula. Section~\ref{sec:remarks} contains brief remarks on the Picard group and descent spectral sequence.

\section{The Morava stabilizer Lie algebra}\label{sec:lie}

Let \(D_n\) be the central division algebra of invariant \(1/n\) over \(\Q_p\), let \(\mathcal O_{D_n}\) be its maximal order, and let \(\mathfrak p\) be the maximal ideal of \(\mathcal O_{D_n}\) \cite{HS}. The strict Morava stabilizer group is
\[
S_n=\mathcal O_{D_n}^{\times},
\]
and its pro-\(p\) radical is
\[
S_n^1=\ker\bigl(S_n\to \F_{p^n}^{\times}\bigr),
\]
where the quotient is the residue-field unit group. Its Lie algebra over \(\Q_p\) is
\[
\g_n=D_n
\]
with the commutator bracket \([x,y]=xy-yx\).

\begin{proposition}\label{prop:lie-structure}
The center of \(\g_n\) is the one-dimensional subspace \(\Q_p\cdot1\). The derived algebra is
\[
[\g_n,\g_n]=D_n^0=\{x\in D_n:\Tr(x)=0\},
\]
where \(\Tr\) denotes the reduced trace. The algebra \(D_n^0\) has dimension \(n^2-1\); for \(n\ge2\) it is a non-split \(\Q_p\)-form of \(\fsl_n\) (and for \(n=1\) it is zero). Consequently
\[
\g_n=\Q_p\cdot1\oplus D_n^0
\]
as a direct sum of Lie algebras.
\end{proposition}

\begin{proof}
The center of the central simple algebra \(D_n\) is \(\Q_p\), and scalar multiples of \(1\) commute with all elements. The reduced trace of every commutator vanishes, so \([D_n,D_n]\subseteq D_n^0\). Choose a splitting field \(K\) of \(D_n\). Then \(D_n\otimes_{\Q_p}K\cong M_n(K)\), where the commutator subspace equals the trace-zero subspace of dimension \(n^2-1\). Since forming commutators commutes with base change, \(\dim_{\Q_p}[D_n,D_n]=n^2-1=\dim_{\Q_p}D_n^0\); hence \([D_n,D_n]=D_n^0\). The algebra \(D_n^0\) is semisimple because it becomes isomorphic to \(\fsl_n(K)\) after finite extension of scalars (for \(n=1\), both \(D_1^0\) and \(\fsl_1\) are zero). Finally \(D_n=\Q_p\cdot1\oplus D_n^0\) as Lie algebras, since \(\Q_p\cdot1\) is central and \(D_n^0\) is an ideal. Note that \(\Tr(1)=n\neq0\) in \(\Q_p\).
\end{proof}

\begin{lemma}\label{lem:character}
Let \(\chi\colon S_n\to\Z_p^\times\) be a continuous character and let \(d\chi\colon\g_n\to\Q_p\) be its derivative. Then \(d\chi\) is a Lie algebra homomorphism, it vanishes on \(D_n^0=[\g_n,\g_n]\), and therefore is a scalar multiple of the projection onto the center. If \(\chi\) is nontrivial on \(S_n^1\), then \(d\chi\neq0\).
\end{lemma}

\begin{proof}
The target \(\Q_p=\operatorname{Lie}(\Z_p^\times)\) is abelian, hence the derivative vanishes on commutators. Since \(\g_n=\Q_p\cdot1\oplus D_n^0\), it factors through the one-dimensional center quotient. If \(d\chi=0\), then \(\chi|_{S_n^1}\) is analytic on an open subgroup of \(S_n^1\) (see \cite[Part II, Chapter V]{Serre}) with zero derivative there, hence is trivial on that open subgroup and therefore locally constant. Since \(S_n^1\) is a pro-\(p\) group, its image would be a finite \(p\)-subgroup of \(1+p\Z_p\); for odd \(p\), \(1+p\Z_p\cong\Z_p\) is torsion-free and hence contains no nontrivial finite \(p\)-subgroup, so the image is trivial. Thus nontriviality on \(S_n^1\) forces \(d\chi\neq0\).
\end{proof}

\begin{remark}\label{rem:h1}
The quotient \(\g_n/[\g_n,\g_n]\cong\Q_p\) gives a nonzero homomorphism
\(S_n^1\to\Z_p\). Indeed, under \(p>n+1\) we have \(p\nmid n\). For
\(x\in\mathfrak p\), left multiplication by \(x\) is nilpotent on
\(\mathcal O_{D_n}/p\mathcal O_{D_n}\) (since \(x^n\in p\mathcal O_{D_n}\)),
so its regular trace vanishes modulo \(p\); as the regular trace is
\(n\operatorname{Tr}(x)\) and \(p\nmid n\), we get \(\operatorname{Tr}(x)\in p\Z_p\).
Conversely \(\operatorname{Tr}(\varpi^n)=\operatorname{Tr}(p)=np\) with \(p\nmid n\)
shows \(\operatorname{Tr}(\mathfrak p)=p\Z_p\). Normalize the valuation by \(v_p(p)=1\); then every \(x\in\mathfrak p\) satisfies \(v_p(x)\ge 1/n>1/(p-1)\) (in particular \(v_p(\varpi)=1/n\)), so the \(p\)-adic logarithm converges on \(1+\mathfrak p\).
The map
\[
f_0\colon S_n^1\longrightarrow\Z_p,\qquad
f_0(x)=p^{-1}\Tr(\log x),
\]
takes values in \(\Z_p\). It is a continuous homomorphism: in the
Baker--Campbell--Hausdorff formula for \(\log(xy)\), every correction term is an
iterated commutator, and reduced trace vanishes on \([D_n,D_n]=D_n^0\). To check
that \(f_0\) is nonzero, choose a uniformizer \(\varpi\in\mathfrak p\) with
\(\varpi^n=p\); such a uniformizer exists in the standard cyclic-algebra
presentation \(D_n=(L/\Q_p,\sigma,p)\) of the division algebra of invariant \(1/n\),
where \(\varpi\) is the standard generator and \(\varpi^n=p\). Then the reduced
trace vanishes on \(\varpi^j\) for \(1\le j<n\), while
\(\Tr(\varpi^{mn})=\Tr(p^m)=n p^m\), so
\[
\begin{aligned}
\Tr(\log(1+\varpi))
&=\sum_{m\ge1}\frac{(-1)^{mn+1}}{mn}\,\Tr(\varpi^{mn})\\
&=\sum_{m\ge1}\frac{(-1)^{mn+1}}{m}\,p^m
=\pm\left(p+O(p^2)\right).
\end{aligned}
\]
Consequently \(f_0(1+\varpi)=\pm(1+O(p))\) is a unit in \(\Z_p\), and \(f_0\)
is nonzero. The Teichm\"uller units form a subgroup
\(\mu_{p^n-1}\subset S_n\) mapping isomorphically onto the residue-field
unit group, and \(S_n=S_n^1\rtimes\mu_{p^n-1}\). Since \(f_0\) is invariant
under conjugation by \(S_n\) (reduced trace and the logarithm are invariant
under conjugation), in particular by the Teichm\"uller factor, it extends to
a continuous homomorphism \(f\colon S_n\to\Z_p\) by setting \(f=0\) on
\(\mu_{p^n-1}\).
\end{remark}

\section{Chevalley--Eilenberg cohomology}\label{sec:ce}

For a linear form \(\lambda\in(\g_n)^*\) vanishing on \(D_n^0\), let \(\Q_p(\lambda)\) denote the one-dimensional \(\g_n\)-module on which \(D_n^0\) acts trivially and on which the center acts by \(\lambda\).

\begin{theorem}\label{thm:twisted}
Let \(\lambda\colon\g_n\to\Q_p\) be a linear form vanishing on \(D_n^0\).
\begin{enumerate}
\item If \(\lambda\neq0\), then
\[
H^s(\g_n;\Q_p(\lambda))=0\qquad\text{for every }s\ge0.
\]
\item If \(\lambda=0\), then for every \(s\ge0\),
\[
H^s(\g_n;\Q_p)\cong
H^s(D_n^0;\Q_p)\oplus H^{s-1}(D_n^0;\Q_p),
\]
with the convention \(H^{-1}=0\).
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:lie-structure}, \(\g_n=\Q_p\cdot1\oplus D_n^0\) is a direct sum of Lie algebras and \(D_n^0\) acts trivially on \(\Q_p(\lambda)\). The K\"unneth formula for Lie algebra cohomology gives
\[
H^*(\g_n;\Q_p(\lambda))\cong
H^*(D_n^0;\Q_p)\otimes H^*(\Q_p;\Q_p(\lambda)).
\]
For the one-dimensional abelian Lie algebra \(\Q_p\) with basis \(z\), the Chevalley--Eilenberg complex is
\[
0\longrightarrow\Q_p(\lambda)
\xrightarrow{\ m\mapsto\lambda(z)m\ }
\Q_p(\lambda)\longrightarrow0.
\]
If \(\lambda\neq0\), then \(\lambda(z)\neq0\) and this two-term complex is acyclic. If \(\lambda=0\), the differential is zero, so
\(H^*(\Q_p;\Q_p)\cong\Lambda(\tau)\) with \(|\tau|=1\). The K\"unneth formula and regrouping bidegrees give the second assertion.
\end{proof}

\begin{theorem}[Semisimple coefficients]\label{thm:semisimple-coeff}
Let \(V\) be a finite-dimensional \(\g_n\)-module over \(\Q_p\), and let
\(\rho\colon\g_n\to\mathfrak{gl}(V)\) be the action.
\begin{enumerate}
\item If \(\rho(1)=\lambda\,\mathrm{id}_V\) with \(\lambda\neq0\), then
\[
H^s(\g_n;V)=0\qquad\text{for every }s\ge0.
\]
\item If \(\rho(1)=0\), then the action factors through \(D_n^0\), and
\[
H^s(\g_n;V)\cong
\bigl(H^s(D_n^0;\Q_p)\otimes V^{D_n^0}\bigr)
\oplus
\bigl(H^{s-1}(D_n^0;\Q_p)\otimes V^{D_n^0}\bigr).
\]
In particular,
\[
H^s(\g_n;V)\cong H^s(\g_n;\Q_p)\otimes V^{D_n^0}
\]
as graded \(\Q_p\)-vector spaces.
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:lie-structure}, \(\g_n=\Q_p\cdot1\oplus D_n^0\) is a direct sum of Lie algebras. The Chevalley--Eilenberg complex is the tensor product of the complex of \(D_n^0\) with the two-term complex of the center. If \(\rho(1)=\lambda\,\mathrm{id}_V\) with \(\lambda\neq0\), the central complex is acyclic, so the tensor product is acyclic; this proves (1).

Now assume \(\rho(1)=0\). Then the representation factors through \(D_n^0\), and the central differential vanishes, so the center contributes an exterior algebra \(\Lambda(\tau)\) with \(|\tau|=1\). Thus
\[
H^*(D_n;V)\cong H^*(D_n^0;V)\otimes\Lambda(\tau).
\]
The Lie algebra \(D_n^0\) is semisimple in characteristic zero. By the classical Whitehead theorem \cite{Bourbaki,Serre} (equivalently, by the standard Casimir-element argument), for every nontrivial finite-dimensional irreducible \(D_n^0\)-module \(W\) one has
\[
H^s(D_n^0;W)=0\qquad\text{for all }s\ge0.
\]
Complete reducibility of finite-dimensional representations of a semisimple Lie algebra in characteristic zero yields
\[
H^s(D_n^0;V)\cong H^s(D_n^0;\Q_p)\otimes V^{D_n^0},
\]
since the multiplicity of the trivial module in \(V\) is \(\dim V^{D_n^0}\). Tensoring with \(\Lambda(\tau)\) and regrouping degrees proves (2).
\end{proof}

\begin{theorem}[Central-operator formula]\label{thm:nilpotent}
Let \(V\) be a finite-dimensional \(\g_n\)-module over \(\Q_p\), and let
\(N=\rho(1)\in\operatorname{End}_{\Q_p}(V)\) be the action of the central element
\(1\in\g_n\). Then \(N\) preserves \(V^{D_n^0}\), and for every \(s\ge0\),
\[
H^s(\g_n;V)\cong
\left(H^s(D_n^0;\Q_p)\otimes\ker N|_{V^{D_n^0}}\right)
\oplus
\left(H^{s-1}(D_n^0;\Q_p)\otimes\operatorname{coker}N|_{V^{D_n^0}}\right).
\]
If \(N=0\), the formula reduces to Theorem~\ref{thm:semisimple-coeff}(2). If the restriction \(N|_{V^{D_n^0}}\) is semisimple, then
\[
V^{D_n^0}=\ker(N|_{V^{D_n^0}})\oplus\operatorname{im}(N|_{V^{D_n^0}}),
\]
and the quotient projection identifies \(\operatorname{coker}(N|_{V^{D_n^0}})\) canonically with \(\ker(N|_{V^{D_n^0}})=V^{D_n}\), where \(V^{D_n}=(\ker N)\cap V^{D_n^0}\); hence
\[
H^s(\g_n;V)\cong H^s(\g_n;\Q_p)\otimes_{\Q_p} V^{D_n}.
\]
\end{theorem}

\begin{proof}
Because \(1\) is central in \(\g_n\), the operator \(N=\rho(1)\) commutes with the action of \(h:=D_n^0\) and therefore preserves \(V^h\). Since \(h\) is semisimple over a field of characteristic zero, the finite-dimensional \(h\)-module \(V\) is completely reducible; write
\[
V=V^h\oplus W,
\]
where \(W\) is the sum of the nontrivial \(h\)-isotypic components. Because \(N\) is \(h\)-linear, it preserves both \(V^h\) and \(W\). By Whitehead vanishing, \(H^*(h;W)=0\), so the projection \(V\to V^h\) induces a quasi-isomorphism
\[
C^*(h;V)\longrightarrow C^*(h;V^h)\cong C^*(h;\Q_p)\otimes_{\Q_p}V^h
\]
that commutes with \(N\). The Chevalley--Eilenberg complex for
\(\g_n=\Q_p\cdot1\oplus h\) is obtained by adjoining the central two-term complex
\[
0\longrightarrow V\xrightarrow{\ N\ }V\longrightarrow0
\]
to the \(h\)-complex. Under the above quasi-isomorphism, this becomes the mapping cone of
\[
1\otimes N\colon H^*(h;\Q_p)\otimes V^h\longrightarrow
H^*(h;\Q_p)\otimes V^h.
\]
Taking its cohomology gives
\(H^0=\ker N\) and \(H^1=\operatorname{coker}N\), both computed on \(V^h=V^{D_n^0}\). Since \(1\otimes N\) preserves the \(h\)-cohomological degree, tensoring with \(H^*(D_n^0;\Q_p)\) and regrouping degrees yields the displayed formula.
\end{proof}

\begin{corollary}[Adjoint coefficients]\label{cor:adjoint}
For the adjoint \(\g_n\)-module \(V=D_n\), one has
\[
H^s(\g_n;D_n)\cong H^s(\g_n;\Q_p)
\qquad\text{for all }s\ge0.
\]
For the adjoint \(D_n^0\)-module \(V=D_n^0\),
\[
H^s(\g_n;D_n^0)=0
\qquad\text{for all }s\ge0.
\]
\end{corollary}

\begin{proof}
For the adjoint action of \(\g_n\) on \(D_n\), the central element \(1\) acts trivially, and
\[
D_n^{D_n^0}=\{x\in D_n:[x,y]=0\text{ for all }y\in D_n^0\}=\Q_p\cdot1,
\]
because \(D_n^0\) is a semisimple Lie algebra with center \(0\) and \(D_n=\Q_p\cdot1\oplus D_n^0\). Hence the coefficient theorem gives
\[
H^s(\g_n;D_n)\cong H^s(\g_n;\Q_p)\otimes\Q_p\cdot1\cong H^s(\g_n;\Q_p).
\]
For the adjoint module \(D_n^0\), its invariants under \(D_n^0\) are the center of \(D_n^0\), which is zero because \(D_n^0\) is semisimple. Hence all cohomology groups vanish.
\end{proof}

\begin{theorem}[General semisimple coefficient theorem]\label{thm:general-semisimple}
Let \(k\) be a field of characteristic zero, let \(\mathfrak h\) be a finite-dimensional semisimple Lie algebra over \(k\), and let \(V\) be a finite-dimensional \(\mathfrak h\)-module. Then
\[
H^s(\mathfrak h;V)\cong H^s(\mathfrak h;k)\otimes_k V^{\mathfrak h}
\qquad\text{for all }s\ge0.
\]
If \(\mathfrak g=kz\oplus\mathfrak h\) is the direct sum with a one-dimensional central Lie algebra \(kz\), and \(V\) is a finite-dimensional \(\mathfrak g\)-module with \(N=\rho(z)\), then
\[
H^s(\mathfrak g;V)\cong
\left(H^s(\mathfrak h;k)\otimes\ker N|_{V^{\mathfrak h}}\right)
\oplus
\left(H^{s-1}(\mathfrak h;k)\otimes\operatorname{coker}N|_{V^{\mathfrak h}}\right)
\]
for all \(s\ge0\).
\end{theorem}

\begin{proof}
Complete reducibility of finite-dimensional representations of a semisimple Lie algebra holds in characteristic zero, so \(V\) is a direct sum of irreducible \(\mathfrak h\)-modules. The Whitehead theorem \cite{Bourbaki,Serre} (proved, for example, using the Casimir element) gives \(H^s(\mathfrak h;W)=0\) for every nontrivial finite-dimensional irreducible \(\mathfrak h\)-module \(W\) and every \(s\ge0\). To justify this over an arbitrary characteristic-zero field \(k\), extend scalars to an algebraic closure \(\bar k\): every irreducible constituent remains nontrivial after extension because invariants commute with flat field extension, the Whitehead theorem is applied over \(\bar k\), and flat base change identifies Lie algebra cohomology and invariants after extension of scalars. Since the trivial isotypic component of \(V\) is \(V^{\mathfrak h}\), this gives
\(H^s(\mathfrak h;V)\cong H^s(\mathfrak h;k)\otimes_k V^{\mathfrak h}\).

The second formula follows by taking the tensor product of the Chevalley--Eilenberg complex of \(\mathfrak h\) with coefficients in \(V\) with the two-term central complex \(V\xrightarrow{N}V\), exactly as in the proof of Theorem~\ref{thm:nilpotent}.
\end{proof}

\begin{corollary}\label{cor:poincare}
Let \(K/\Q_p\) be a splitting field of \(D_n\). Then there is an isomorphism of graded \(K\)-algebras
\[
H^*(D_n^0;\Q_p)\otimes_{\Q_p}K
\cong \Lambda_K(x_3,x_5,\dots,x_{2n-1}),
\qquad |x_{2i-1}|=2i-1.
\]
Consequently the Betti numbers of \(H^*(D_n^0;\Q_p)\) are those of the exterior algebra on generators in degrees \(3,5,\dots,2n-1\), and the Poincar\'e series of \(H^*(D_n^0;\Q_p)\) is
\[
\prod_{i=2}^{n}(1+t^{2i-1}).
\]
In particular, the top nonzero cohomological degree is \(n^2-1\). Moreover, the cohomology algebra over \(\Q_p\) itself is exterior on generators of degrees \(3,5,\dots,2n-1\).
\end{corollary}

\begin{proof}
Over the splitting field \(K\), the trace-zero form \(D_n^0\) becomes isomorphic to \(\fsl_n(K)\). The Chevalley--Eilenberg theorem for split semisimple Lie algebras \cite{CE,Ravenel} gives
\[
H^*(\fsl_n(K);K)\cong\Lambda_K(x_3,x_5,\dots,x_{2n-1}).
\]
The Chevalley--Eilenberg complex is finite-dimensional and commutes with field extension, hence
\[
H^*(D_n^0;\Q_p)\otimes_{\Q_p}K
\cong H^*(D_n^0\otimes_{\Q_p}K;K).
\]
Comparing dimensions gives the Betti numbers over \(\Q_p\), and the top degree is
\(3+5+\cdots+(2n-1)=n^2-1\). For the algebra structure over \(\Q_p\), note that each group \(H^{2i-1}(D_n^0;\Q_p)\) with \(2\le i\le n\) is one-dimensional. Choose a nonzero class \(x_{2i-1}\) in each of these odd degrees. After extending scalars to \(K\), their images are nonzero scalar multiples of the standard exterior generators of \(H^*(\fsl_n(K);K)\). The images of the squarefree monomials in the \(x_{2i-1}\) are therefore nonzero scalar multiples of distinct standard basis monomials, so these monomials are linearly independent. Since the exterior algebra on \(n-1\) generators has total dimension \(2^{n-1}\), which equals the total dimension of \(H^*(D_n^0;\Q_p)\), the monomials in the classes \(x_3,x_5,\dots,x_{2n-1}\) form a basis. Hence
\[
H^*(D_n^0;\Q_p)\cong\Lambda_{\Q_p}(x_3,x_5,\dots,x_{2n-1})
\]
as graded \(\Q_p\)-algebras, without any further descent argument.
\end{proof}

\begin{corollary}\label{cor:semisimple-duality}
In the situation of Theorem~\ref{thm:general-semisimple}, \(\mathfrak g\) is unimodular of dimension \(\dim\mathfrak h+1=d\), and for every finite-dimensional \(\mathfrak g\)-module \(V\),
\[
H^s(\mathfrak g;V)\cong H^{d-s}(\mathfrak g;V^\vee)^\vee
\qquad(0\le s\le d).
\]
\end{corollary}

\begin{proof}
A semisimple Lie algebra is unimodular, and a central direct summand contributes zero to \(\operatorname{tr}(\operatorname{ad}_x)\); hence \(\mathfrak g\) is unimodular. Poincar\'e duality for finite-dimensional unimodular Lie algebras with coefficients gives the asserted duality.
\end{proof}

\section{Action of inner automorphisms}\label{sec:inner}

\begin{lemma}\label{lem:inner}
Let \(\mathfrak h\) be a finite-dimensional Lie algebra over a field \(k\) of characteristic zero. For every \(x\in\mathfrak h\), the derivation \(\operatorname{ad}_x\) acts trivially on \(H^*(\mathfrak h;k)\); in particular, if \(\mathfrak h\) is the Lie algebra of a connected algebraic group over \(k\), every inner automorphism of \(\mathfrak h\) acts trivially on \(H^*(\mathfrak h;k)\). Moreover, every \(\Q_p\)-algebra automorphism of the central simple algebra \(D_n\) acts trivially on \(H^*(D_n^0;\Q_p)\) and on \(H^*(D_n;\Q_p)\).
\end{lemma}

\begin{proof}
For \(x\in\mathfrak h\), consider the contraction \(i_x\) on the Chevalley--Eilenberg complex. The Cartan formula gives
\[
L_x=[d,i_x]=d\,i_x+i_x\,d,
\]
where \(L_x\) is the action of \(x\) by the derivation \(\operatorname{ad}_x\). Thus \(L_x\) is nullhomotopic on the cochain complex, so \(\operatorname{ad}_x\) acts trivially on cohomology.

Now let \(\mathfrak h=D_n^0\) and let \(\overline G=D_n^\times/\Q_p^\times\) be the adjoint algebraic group, which is connected in characteristic zero. Its action on the Chevalley--Eilenberg complex is algebraic, and since the complex is finite-dimensional and the differential is \(\overline G\)-equivariant, the induced action on the cohomology \(H^*(D_n^0;\Q_p)\) is an algebraic (rational) representation; indeed, in characteristic zero kernels, images, and quotients of finite-dimensional rational representations remain rational. Its differential is zero by the preceding argument. For a rational representation \(\varphi\colon\overline G\to\operatorname{GL}(W)\) in characteristic zero, \(\ker\varphi\) is a closed algebraic subgroup; if \(d\varphi=0\), then the standard identity \(\operatorname{Lie}(\ker\varphi)=\ker(d\varphi)\) for algebraic groups in characteristic zero gives \(\operatorname{Lie}(\ker\varphi)=\operatorname{Lie}\overline G\), so \(\ker\varphi\) contains the identity component of \(\overline G\). As \(\overline G\) is connected, \(\ker\varphi=\overline G\) and therefore \(\varphi\) is trivial. Thus every automorphism \(\operatorname{Ad}_a\) (\(a\in D_n^\times\)) acts trivially on \(H^*(D_n^0;\Q_p)\).

By the Skolem--Noether theorem every \(\Q_p\)-algebra automorphism of the central simple algebra \(D_n\) is of the form \(\operatorname{Ad}_a\). Therefore all such automorphisms act trivially. Since \(D_n=\Q_p\cdot1\oplus D_n^0\) as a direct sum of Lie algebras, the same holds for \(H^*(D_n;\Q_p)\).
\end{proof}

\begin{corollary}\label{cor:finite-action}
Let \(F=S_n/S_n^1\cong\F_{p^n}^{\times}\). Then \(F\) acts trivially on \(H^*(D_n;\Q_p)\). If \(G_n^{\mathrm{fin}}=S_n\rtimes\Gal(\F_{p^n}/\F_p)\) and \(p>n\), then the finite quotient
\[
G_n^{\mathrm{fin}}/S_n^1
\]
has order \(n(p^n-1)\), prime to \(p\), and acts trivially on \(H^*(D_n;\Q_p)\).
\end{corollary}

\begin{proof}
An element of \(S_n/S_n^1\) lifts to a unit \(a\in\mathcal O_{D_n}^{\times}\). Its action on \(D_n\) is the inner automorphism \(\operatorname{Ad}_a\), hence is trivial on cohomology by Lemma~\ref{lem:inner}. A Galois automorphism of \(\F_{p^n}\) induces a \(\Q_p\)-algebra automorphism of \(D_n\), which is inner by Skolem--Noether. Since \(p>n\), \(p\) does not divide \(n\), and \(p\) does not divide \(p^n-1\), so the quotient order is prime to \(p\).
\end{proof}

\section{Continuous cohomology of the stabilizer groups}\label{sec:group}

Throughout this section \(p\) is odd. Statements involving the simplicity of \(D_n^0\) and the tensor-square computation require \(n\ge2\); the case \(n=1\) is treated separately in Corollary~\ref{cor:n1}. Recall from Symonds--Weigel \cite{SW} and Henn \cite{Henn} that \(S_n\) has nontrivial \(p\)-torsion precisely when \(p-1\mid n\); hence \(S_n\) is \(p\)-torsion-free when \(p-1\nmid n\), and \(G_n^{\mathrm{fin}}\) is \(p\)-torsion-free when in addition \(p\nmid n\). In the general-coefficient statements we impose the convenient sufficient condition \(p>n+1\), which implies both \(p-1\nmid n\) and \(p\nmid n\). Under this condition every open subgroup of \(S_n^1\) contains a normal uniform open subgroup of the same \(\Q_p\)-Lie algebra \(D_n\). Similarly, every open subgroup of \(S_n\) or \(G_n^{\mathrm{fin}}\) contains an open normal uniform subgroup contained in \(S_n^1\).

Let \(S\) be either \(S_n\) or \(G_n^{\mathrm{fin}}\). Put
\[
Q=S/S_n^1.
\]
When \(S=S_n\), \(Q\cong\F_{p^n}^{\times}\) has order \(p^n-1\). When \(S=G_n^{\mathrm{fin}}\) and \(p>n\), \(Q\) has order \(n(p^n-1)\). In both cases \(Q\) is finite of order prime to \(p\).

We need two elementary facts. The first is the standard vanishing of positive-degree cohomology of a finite group with coefficients in a \(\Q_p\)-vector space; the second is the analyticity of continuous representations on an open subgroup.

\begin{lemma}\label{lem:analytic-finite}
Let \(G\) be a compact \(p\)-adic analytic group and let \(V\) be a finite-dimensional continuous \(\Q_p\)-representation of \(G\).
\begin{enumerate}
\item If \(K\) is a finite group and \(M\) is a \(\Q_p\)-vector space (not necessarily finite-dimensional) with a continuous \(K\)-action, then \(H^i(K;M)=0\) for all \(i>0\), and taking \(K\)-invariants is an exact functor. Consequently, formation of invariants commutes with finite-dimensional duality over \(\Q_p\).
\item There exists an open subgroup \(G_0\subseteq G\) on which the homomorphism \(\rho\colon G\to\operatorname{GL}(V)\) is analytic. Consequently, for every uniform open subgroup \(W\subseteq G_0\), Lazard's comparison gives an isomorphism
\[
H^*_{\mathrm{cts}}(W;V)\cong H^*(\operatorname{Lie}W;V).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), \(K\) is finite and \(1/|K|\in\Q_p\), so the usual averaging operator over \(K\) is well defined on every \(\Q_p\)-vector space; averaging a linear section gives an exact splitting and a contracting homotopy on the standard bar resolution, proving the vanishing and exactness without any finite-dimensionality assumption on \(M\). The duality assertion follows because for a finite-dimensional continuous \(K\)-module \(W\), \((W^\vee)^K\cong (W^K)^\vee\) and \(\Q_p[K]\) is semisimple.

For (2), this is the standard fact that every continuous homomorphism from a compact \(p\)-adic analytic group to \(\operatorname{GL}(V)\) is analytic on an open subgroup (see \cite[Part II, Chapter V]{Serre} and \cite{Lazard}). Restricting to a normal uniform open subgroup inside \(G_0\) and applying Lazard's comparison \cite{Lazard} gives the displayed isomorphism. This comparison is natural with respect to group automorphisms and coefficient maps and is compatible with cup products.
\end{proof}

We record explicitly that complete reducibility fails in this setting.

\begin{remark}\label{rem:nonsemisimple}
Continuous finite-dimensional \(\Q_p\)-representations of compact \(p\)-adic analytic groups need not be completely reducible, even in characteristic zero, and an operator commuting with the group need not be semisimple. For \(G=\Z_p\) and \(E=\begin{pmatrix}0&1\\0&0\end{pmatrix}\), the formula
\[
\rho(t)=I_2+tE
\]
defines a continuous representation on \(\Q_p^2\) whose invariant line \(\Q_p e_1\) has no invariant complement. Similarly, assuming \(p>n+1\), for \(G=S_n^1\) one can use the nonzero continuous homomorphism \(f_0\colon S_n^1\to\Z_p\) of Remark~\ref{rem:h1} and set
\[
\rho(g)=I_2+f_0(g)E.
\]
Then
\[
d\rho(1)=\lambda(1)E=\frac{n}{p}E\neq0
\]
is nilpotent, where \(\lambda=p^{-1}\Tr\colon D_n\to\Q_p\) and \(p\nmid n\). In this example \(V^{S_n^1}=\Q_p e_1\), while the nonzero class \([f_0]\in H^1(S_n^1;\Q_p)\) satisfies \([f_0]\cup e_1=0\) in \(H^1(S_n^1;V)\), because the cocycle \(g\mapsto f_0(g)e_1\) is the coboundary of \(e_2\). Thus the cup-product form of the invariant-coefficient formula genuinely fails without the semisimplicity hypothesis.
\end{remark}

For a finite-dimensional \(G\)-module \(V\), write
\[
V^G=\{v\in V:\rho(g)v=v\ \text{for all }g\in G\}.
\]
Write \(d\rho\colon D_n\to\mathfrak{gl}(V)\) for the differentiated Lie-algebra representation on an open subgroup as in Lemma~\ref{lem:analytic-finite}; it is independent of the chosen open subgroup. Put
\[
h=D_n^0,\qquad
V^h=\{v\in V:d\rho(x)v=0\ \text{for all }x\in h\},\qquad
N=d\rho(1)|_{V^h}.
\]
Since \(1\) is central in \(D_n\), \(N\) preserves \(V^h\) and commutes with the action of \(G\) (because \(\operatorname{Ad}_g(1)=1\)). For any such \(G\) we also write
\[
V^{D_n}=\{v\in V:d\rho(x)v=0\ \text{for all }x\in D_n\}=\ker N|_{V^h}.
\]
Note that \(V^G\subseteq V^{D_n}\), and \(V^G=(\ker N)^G\).

We record two elementary consequences of the definitions.

\begin{lemma}\label{lem:semisimple-N}
Assume \(p>n+1\), let \(S\) be \(S_n\), \(G_n^{\mathrm{fin}}\), or an open subgroup of one of these groups, and let \(V\) be a finite-dimensional continuous \(\Q_p\)-representation of \(S\).
\begin{enumerate}
\item If \(V\) is completely reducible as a continuous \(S\)-module, then \(N=d\rho(1)|_{V^{D_n^0}}\) is semisimple.
\item If the restriction of \(V\) to \(S\cap S_n\) extends to a rational algebraic representation of \(D_n^\times\), then \(N\) is semisimple.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), write \(V=\bigoplus_i V_i\) with each \(V_i\) an irreducible \(S\)-submodule. Each \(V_i\) is \(S\)-stable and hence stable under the differentiated Lie-algebra action of \(D_n\); in particular, \(d\rho(1)\) preserves every \(V_i\). Also \(V_i^{D_n^0}\) is \(S\)-stable, so irreducibility gives either \(V_i^{D_n^0}=0\) or \(V_i^{D_n^0}=V_i\), and
\[
V^{D_n^0}=\bigoplus_i V_i^{D_n^0}.
\]
In the first case the summand does not contribute to \(V^{D_n^0}\); in the second case \(d\rho(1)|_{V_i}\in\operatorname{End}_S(V_i)\), which is a finite-dimensional division algebra over \(\Q_p\). Every element of such an algebra is algebraic over \(\Q_p\) with separable minimal polynomial, hence is semisimple as a \(\Q_p\)-linear operator. Thus \(N\) is semisimple on each summand contributing to \(V^{D_n^0}\), and therefore on \(V^{D_n^0}\).

For (2), view \(D_n^\times\) as the \(\Q_p\)-points of the connected reductive algebraic group \(\mathbf D_n^\times\), an inner form of \(\mathrm{GL}_n\). In characteristic zero every rational representation of a reductive algebraic group is semisimple, and the action of the central scalar torus is diagonalizable; its differential sends the central Lie-algebra element \(1\in D_n\) to \(N\). Hence \(N\) is semisimple on \(V\). Since \(N\) commutes with the \(D_n^0\)-action, it preserves \(V^{D_n^0}\), and the restriction of a semisimple operator to an invariant subspace is semisimple. Thus \(N|_{V^{D_n^0}}\) is semisimple.
\end{proof}

\begin{lemma}[Equivariant central-operator decomposition]\label{lem:equivariant-central}
Let \(G\) be a group acting by Lie-algebra automorphisms on a finite-dimensional semisimple Lie algebra \(\mathfrak h\) over \(\Q_p\), and let \(V\) be a finite-dimensional module over \(\Q_p z\oplus\mathfrak h\) equipped with a compatible action of \(G\). Compatibility means
\[
g\cdot(x\cdot v)=(gx)\cdot(gv)
\]
for \(g\in G\), \(x\in\Q_p z\oplus\mathfrak h\), and \(v\in V\). Assume that \(G\) fixes \(z\) and acts trivially on \(H^*(\mathfrak h;\Q_p)\), and put \(N=\rho(z)\). Then \(N\) preserves \(V^{\mathfrak h}\), commutes with \(G\), and there is a \(G\)-equivariant isomorphism
\[
\begin{aligned}
H^s(\Q_p z\oplus\mathfrak h;V)\cong{}&
\left(H^s(\mathfrak h;\Q_p)\otimes_{\Q_p}\ker N|_{V^{\mathfrak h}}\right)\\
&\oplus
\left(H^{s-1}(\mathfrak h;\Q_p)\otimes_{\Q_p}\operatorname{coker}N|_{V^{\mathfrak h}}\right).
\end{aligned}
\]
\end{lemma}

\begin{proof}
Let \(\Omega\) be the Casimir element of \(\mathfrak h\) associated with its Killing form. Every Lie-algebra automorphism preserves the Killing form, so \(\Omega\) is \(G\)-invariant. Since \(\mathfrak h\) is semisimple and the ground field has characteristic zero, complete reducibility and the nonvanishing of the Casimir eigenvalue on nontrivial irreducible summands show that \(\Omega\) acts as zero on \(V^{\mathfrak h}\) and invertibly on the sum of the nontrivial \(\mathfrak h\)-isotypic components. Hence
\[
V=V^{\mathfrak h}\oplus W,\qquad W:=\operatorname{im}\Omega,
\]
is a decomposition into \(\mathfrak h\)-submodules that is also \(G\)-equivariant. Moreover, \(N=\rho(z)\) commutes with the \(\mathfrak h\)-action (because \(z\) is central) and with \(G\) (because \(z\) is fixed by \(G\) and the action is compatible); in particular, \(N\) commutes with \(\Omega\) and preserves both \(V^{\mathfrak h}\) and \(W\).

By complete reducibility and Whitehead's theorem, every irreducible constituent of \(W\) is a nontrivial \(\mathfrak h\)-module, so \(H^*(\mathfrak h;W)=0\). Consequently the \(G\)-equivariant projection \(\pi\colon V\to V^{\mathfrak h}\) induces a \(G\)-equivariant quasi-isomorphism
\[
C^*(\mathfrak h;V)\longrightarrow C^*(\mathfrak h;V^{\mathfrak h})
\cong C^*(\mathfrak h;\Q_p)\otimes_{\Q_p}V^{\mathfrak h}
\]
which is compatible with \(N\), since \(N\) preserves this decomposition. On cohomology this gives a \(G\)-equivariant isomorphism
\[
H^*(\mathfrak h;V)\cong H^*(\mathfrak h;\Q_p)\otimes_{\Q_p}V^{\mathfrak h}
\]
under which \(N\) acts as \(1\otimes N\); here \(G\) acts trivially on \(H^*(\mathfrak h;\Q_p)\) by hypothesis.

Now the Chevalley--Eilenberg complex of \(\Q_p z\oplus\mathfrak h\) is obtained from the \(\mathfrak h\)-complex by adjoining the central two-term complex with differential \(N\). Passing to the vertical (\(\mathfrak h\)-)cohomology and using the above \(G\)-equivariant identification, the remaining differential is \(1\otimes N\). Since it preserves the \(\mathfrak h\)-degree, the resulting complex decomposes as a direct sum over \(\mathfrak h\)-degree, so its cohomology in degree \(s\) is canonically
\[
\bigl(H^s(\mathfrak h;\Q_p)\otimes_{\Q_p}\ker N|_{V^{\mathfrak h}}\bigr)
\oplus
\bigl(H^{s-1}(\mathfrak h;\Q_p)\otimes_{\Q_p}\operatorname{coker}N|_{V^{\mathfrak h}}\bigr).
\]
All steps are \(G\)-equivariant, and the identification is compatible with \(N\), because \(N\) commutes with \(G\) and with the projection onto \(V^{\mathfrak h}\).
\end{proof}

\begin{proposition}[Lazard descent]\label{prop:lazard-descent}
Assume \(p>n+1\). Let \(G\) be either \(S_n^1\) or an open subgroup of \(S_n^1\), and let \(V\) be a finite-dimensional continuous \(\Q_p\)-representation of \(G\). Put \(h=D_n^0\) and \(N=d\rho(1)|_{V^h}\). Then:
\begin{enumerate}
\item \(H^s(G;\Q_p)\cong H^s(D_n;\Q_p)\) for all \(s\ge0\), as graded \(\Q_p\)-algebras.
\item For every finite-dimensional continuous \(\Q_p\)-representation \(V\) of \(G\), and every \(s\ge0\),
\[
H^s(G;V)\cong
\bigl(H^s(h;\Q_p)\otimes_{\Q_p} V^G\bigr)
\oplus
\bigl(H^{s-1}(h;\Q_p)\otimes_{\Q_p}(\operatorname{coker}N)^G\bigr),
\]
where \(\operatorname{coker}N=V^h/N(V^h)\) and \(H^{-1}=0\).
\end{enumerate}
\end{proposition}

\begin{proof}
Under \(p>n+1\), \(G\) is a torsion-free pro-\(p\) \(p\)-adic analytic group with Lie algebra \(D_n\). By Lemma~\ref{lem:analytic-finite}(2), after shrinking we may choose a normal uniform open subgroup \(U\trianglelefteq G\) with integral Lie lattice \(\mathfrak u=\log U\subset D_n\), a sufficiently deep \(\Z_p\)-lattice in \(D_n\), such that \(V|_U\) is analytic, the \(p\)-adic matrix exponential series converges on \(d\rho(\mathfrak u)\), one has \(\rho(\exp x)=\exp(d\rho(x))\) for every \(x\in\mathfrak u\), and the exponential and logarithm maps identify \(U\) with \(\mathfrak u\) compatibly with the representation. Put \(K=G/U\), a finite group.

By Lazard's comparison (Lemma~\ref{lem:analytic-finite}(2)), we have
\[
H^*(U;V)\cong H^*(D_n;V)
\]
as graded \(K\)-modules, where \(K\) acts by conjugation on \(U\) and through the representation on \(V\); this follows from naturality of Lazard's comparison. Since \(K\) is finite and \(\Q_p\) has characteristic zero, the Lyndon--Hochschild--Serre spectral sequence collapses to its \(i=0\) column (Lemma~\ref{lem:analytic-finite}(1)), giving
\[
H^*(G;V)\cong H^*(U;V)^K.
\]

The group \(G\) acts trivially on \(H^*(h;\Q_p)\): every \(g\in G\subseteq S_n^1\subseteq D_n^\times\) acts on \(D_n\) by the inner automorphism \(\operatorname{Ad}_g\), hence acts trivially on \(H^*(D_n^0;\Q_p)\) by Lemma~\ref{lem:inner}. Moreover, \(G\) acts compatibly with the Lie-algebra action on \(V\) and fixes \(1\in D_n\), so \(N=d\rho(1)|_{V^h}\) commutes with \(G\). Therefore Lemma~\ref{lem:equivariant-central} applies with \(\mathfrak h=h\), \(z=1\), and the acting group \(G\), and gives a \(G\)-equivariant isomorphism
\[
H^*(D_n;V)\cong
H^*(h;\Q_p)\otimes \ker N
\;\oplus\;
H^{*-1}(h;\Q_p)\otimes \operatorname{coker}N ,
\]
where \(N=d\rho(1)|_{V^h}\).

We next check that \(U\) acts trivially on \(\ker N\) and on \(\operatorname{coker}N\). Write \(u=\exp(x)\) with \(x\in\mathfrak u\subseteq D_n\); then \(\rho(u)=\exp(d\rho(x))\). On \(V^h\), the action of \(h=D_n^0\) is zero, so \(d\rho(x)|_{V^h}=tN\) for some \(t\in\Q_p\) depending linearly on \(x\). Hence
\[
\rho(u)|_{V^h}=\exp(tN).
\]
On \(\ker N\) this is the identity. On \(\operatorname{coker}N=V^h/N(V^h)\) we have
\[
\exp(tN)w-w=\sum_{k\ge1}\frac{t^k}{k!}N^kw\in N(V^h),
\]
because each term with \(k\ge1\) lies in \(N(V^h)\). Thus \(U\) acts trivially on both \(\ker N\) and \(\operatorname{coker}N\). Consequently, in the displayed \(G\)-equivariant decomposition, \(U\) also acts trivially on \(H^*(D_n;V)\), so the \(K=G/U\)-action is well defined there, and the \(K\)- and \(G\)-invariants of \(\ker N\) and \(\operatorname{coker}N\) coincide. Using \(H^*(G;V)\cong H^*(U;V)^K\), naturality of Lazard's comparison, and exactness of invariants for the finite group \(K\), we obtain
\[
H^*(G;V)\cong
H^*(h;\Q_p)\otimes(\ker N)^G
\;\oplus\;
H^{*-1}(h;\Q_p)\otimes(\operatorname{coker}N)^G.
\]
Finally \((\ker N)^G=V^G\): if \(v\in\ker N\), then \(d\rho(x)v=0\) for all \(x\in D_n\) because \(\ker N\subseteq V^h\), so \(v\) is fixed by the analytic exponential action of \(U\); hence \(K\)-invariance of \(v\) is equivalent to \(G\)-invariance, and conversely \(V^G\subseteq\ker N\) because fixed vectors have zero derivative. This proves (2).

Taking \(V=\Q_p\) with trivial action gives \(V^h=\Q_p\), \(N=0\), \(V^G=\Q_p\), \(\operatorname{coker}N=\Q_p\), and hence
\[
H^s(G;\Q_p)\cong H^s(h;\Q_p)\oplus H^{s-1}(h;\Q_p)=H^s(D_n;\Q_p)
\]
by Theorem~\ref{thm:twisted}(2). The algebra structure is preserved because Lazard's comparison is compatible with cup products (Lemma~\ref{lem:analytic-finite}(2)) and \(K\) acts trivially on \(H^*(D_n;\Q_p)\) by Lemma~\ref{lem:inner}. This proves (1).
\end{proof}

For the full groups we also keep track of the finite quotient.

\begin{theorem}[Invariant coefficients]\label{thm:group-general}
Assume \(p>n+1\). Let \(S\) be either \(S_n\) or \(G_n^{\mathrm{fin}}\), and let \(V\) be a finite-dimensional continuous \(\Q_p\)-representation of \(S\). Assume that the operator \(N=d\rho(1)|_{V^{D_n^0}}\) is semisimple (for example, this holds if \(V\) is completely reducible as a continuous \(S\)-module, or if the restriction of \(V\) to \(S\cap S_n\) extends to a rational algebraic representation of \(D_n^\times\)). Then for every \(s\ge0\),
\[
H^s(S;V)\cong H^s(D_n;\Q_p)\otimes_{\Q_p} V^S.
\]
More precisely, the cup-product map
\[
H^*(S;\Q_p)\otimes_{\Q_p} V^S\longrightarrow H^*(S;V)
\]
is an isomorphism of graded \(H^*(S;\Q_p)\)-modules.
\end{theorem}

\begin{proof}
Put \(S_1=S_n^1\) and \(Q=S/S_1\). Since \(S_1\) is normal and \(Q\) is finite, the Lyndon--Hochschild--Serre spectral sequence together with Lemma~\ref{lem:analytic-finite}(1) gives
\[
H^*(S;V)\cong H^0\bigl(Q;H^*(S_1;V)\bigr)=H^*(S_1;V)^Q.
\]

Assume first that \(N\) is semisimple on \(V^h\), \(h=D_n^0\). Then \(V^h=\ker N\oplus\operatorname{im}N\), and the projection \(V^h\to V^h/\operatorname{im}N\) identifies \(\ker N=V^{D_n}\) with \(\operatorname{coker}N\) as an \(S_1\)-module. Proposition~\ref{prop:lazard-descent} therefore yields
\[
H^*(S_1;V)\cong
H^*(D_n;\Q_p)\otimes_{\Q_p} V^{S_1},
\]
with \(Q\) acting trivially on the first factor by Corollary~\ref{cor:finite-action} and naturally on \(V^{S_1}\). Taking \(Q\)-invariants gives
\[
H^*(S;V)\cong H^*(D_n;\Q_p)\otimes_{\Q_p} (V^{S_1})^Q
=H^*(D_n;\Q_p)\otimes_{\Q_p} V^S.
\]
Since \(H^*(D_n;\Q_p)\cong H^*(S;\Q_p)\) as graded algebras (by Proposition~\ref{prop:lazard-descent} and Corollary~\ref{cor:finite-action}), this gives the displayed formula.

The cup-product assertion follows as well. By Whitehead's theorem (Theorem~\ref{thm:semisimple-coeff}), the complement of \(V^h\) in \(V\) contributes zero to \(H^*(D_n^0;V)\), so only \(V^h\) contributes to \(H^*(D_n;V)\). On \(V^h\), the semisimple decomposition \(V^h=\ker N\oplus\operatorname{im}N\) splits the central two-term complex into the zero differential on \(\ker N\) and an acyclic invertible-\(N\) complex on \(\operatorname{im}N\). Hence the cup-product map
\[
H^*(D_n;\Q_p)\otimes_{\Q_p} V^{D_n}\longrightarrow H^*(D_n;V)
\]
is an isomorphism of graded \(H^*(D_n;\Q_p)\)-modules, natural in \(V\). Passing to the invariants of the uniform open subgroup and then to \(Q\)-invariants preserves multiplication and yields the stated graded-module isomorphism.
\end{proof}

\begin{corollary}[Irreducible coefficients]\label{cor:irreducible}
Assume \(p>n+1\). Let \(S\) be either \(S_n\) or \(G_n^{\mathrm{fin}}\), and let \(V\) be a nontrivial irreducible finite-dimensional continuous \(\Q_p\)-representation of \(S\). Then
\[
H^s(S;V)=0\qquad\text{for every }s\ge0.
\]

Consequently, only the trivial one-dimensional representation has nonzero continuous cohomology among irreducible finite-dimensional continuous \(\Q_p\)-representations of \(S\); its cohomology is \(H^*(S;\Q_p)\).
\end{corollary}

\begin{proof}
We first check that \(N=d\rho(1)|_{V^{D_n^0}}\) is semisimple. The subspace \(V^{D_n^0}\) is \(S\)-stable because \(D_n^0\) is preserved by the adjoint action of \(S\) and \(1\in D_n\) is fixed. Since \(V\) is irreducible, either \(V^{D_n^0}=0\), in which case \(N\) is semisimple, or \(V^{D_n^0}=V\). In the latter case \(N\) commutes with the \(S\)-action, so \(N\in\operatorname{End}_S(V)\); by Schur's lemma \(\operatorname{End}_S(V)\) is a finite-dimensional division algebra over \(\Q_p\). Every element of such a division algebra has a separable minimal polynomial over \(\Q_p\), hence is diagonalizable over an algebraic closure and is semisimple as a \(\Q_p\)-linear operator. Thus \(N\) is semisimple on \(V^{D_n^0}\). Now either \(V^S=0\) or \(V^S=V\). In the latter case \(S\) acts trivially on the irreducible space \(V\), hence \(V=\Q_p\) is trivial. The claim follows from Theorem~\ref{thm:group-general}.
\end{proof}

\begin{corollary}[Adjoint and tensor coefficients]\label{cor:group-adjoint}
Assume \(p>n+1\) and \(n\ge2\), and let \(S\) be either \(S_n\) or \(G_n^{\mathrm{fin}}\). Then for all \(s\ge0\),
\[
H^s(S;D_n)\cong H^s(S;\Q_p),
\qquad
H^s(S;D_n^0)=0.
\]
For the tensor square of the adjoint module one has
\[
H^s(S;D_n\otimes_{\Q_p}D_n)\cong H^s(S;\Q_p)^{\oplus 2}.
\]
\end{corollary}

\begin{proof}
For the adjoint action of \(S\) on \(D_n\), the operator \(N=d\rho(1)\) is zero because \(1\) is central, so Theorem~\ref{thm:group-general} applies. The \(S\)-invariants are the center \(\Q_p\cdot1\), so the first two isomorphisms and the vanishing follow. For the tensor square, write \(D_n=\Q_p\cdot1\oplus D_n^0\). The invariants under the adjoint action of \(D_n^0\) decompose as
\[
(\Q_p\cdot1\otimes\Q_p\cdot1)\oplus (D_n^0\otimes D_n^0)^{D_n^0};
\]
the cross terms \((\Q_p\cdot1\otimes D_n^0)^{D_n^0}\) and \((D_n^0\otimes\Q_p\cdot1)^{D_n^0}\) vanish because \((D_n^0)^{D_n^0}=Z(D_n^0)=0\). Since \(D_n^0\) is a simple Lie algebra over \(\Q_p\) (its base change to a splitting field is \(\fsl_n\)), its Killing form is nondegenerate and unique up to scalar; hence it provides a one-dimensional space of invariant tensors in \(D_n^0\otimes D_n^0\). The line \(\Q_p\cdot1\otimes\Q_p\cdot1\) and the Killing tensor line are both \(S\)-invariant, because \(S\) acts on \(D_n^0\) by Lie-algebra automorphisms and preserves the Killing form. As \(V^S\subseteq V^{D_n}\), these two lines are all the \(S\)-invariants, so \(\dim (D_n\otimes D_n)^S=2\). Theorem~\ref{thm:group-general} gives the result.
\end{proof}

Theorem~\ref{thm:twisted-intro} is also an immediate consequence.

\begin{proof}[Proof of Theorem~\ref{thm:twisted-intro}]
Let \(\chi\neq1\) be a continuous character of \(S=S_n\) or \(G_n^{\mathrm{fin}}\), and set \(V=\Q_p[\chi]\). Then \(V^S=0\). The operator \(N=d\rho(1)\) is scalar, hence semisimple, so Theorem~\ref{thm:group-general} gives \(H^s(S;V)=0\) for all \(s\).
\end{proof}

We now pass to the integral first cohomology.

\begin{theorem}\label{thm:integral-h1}
Assume \(p\) is odd and \(p>n+1\). Then
\[
H^1(S_n;\Z_p)\cong H^1(G_n^{\mathrm{fin}};\Z_p)\cong\Z_p.
\]
\end{theorem}

\begin{proof}
With trivial continuous action, continuous \(1\)-cocycles are precisely continuous homomorphisms, and all coboundaries vanish; thus
\[
H^1_{\mathrm{cts}}(S;\Z_p)\cong\Hom_{\mathrm{cts}}(S,\Z_p).
\]
Choose a uniform open subgroup \(U\subset S_n^1\). The restriction map
\[
\Hom_{\mathrm{cts}}(S_n^1,\Z_p)\longrightarrow\Hom_{\mathrm{cts}}(U,\Z_p)
\]
is injective: if a continuous homomorphism kills \(U\), it factors through the finite group \(S_n^1/U\), whose image in the torsion-free group \(\Z_p\) must be trivial. Since \(U\) is a finitely generated pro-\(p\) group (a uniform open subgroup of the \(n^2\)-dimensional \(p\)-adic analytic group \(S_n^1\) is topologically generated by \(n^2\) elements), evaluation on a finite topological generating set embeds \(\Hom_{\mathrm{cts}}(U,\Z_p)\) into a finite direct sum of copies of \(\Z_p\). Hence \(\Hom_{\mathrm{cts}}(U,\Z_p)\) is a finitely generated torsion-free \(\Z_p\)-module. Therefore its submodule \(\Hom_{\mathrm{cts}}(S_n^1,\Z_p)\) is also finitely generated and torsion-free.

Every continuous homomorphism \(S_n^1\to\Q_p\) has compact image and hence lands in \(p^{-N}\Z_p\) for some \(N\); consequently
\[
\Hom_{\mathrm{cts}}(S_n^1,\Z_p)\otimes_{\Z_p}\Q_p
\cong\Hom_{\mathrm{cts}}(S_n^1,\Q_p)
\cong H^1_{\mathrm{cts}}(S_n^1;\Q_p).
\]
By Proposition~\ref{prop:lazard-descent} with trivial coefficients,
\[
H^1(S_n^1;\Q_p)\cong H^1(D_n;\Q_p)\cong\Q_p.
\]
Thus \(\Hom_{\mathrm{cts}}(S_n^1,\Z_p)\) has rank one; being finitely generated and torsion-free over the PID \(\Z_p\), it is isomorphic to \(\Z_p\). The normalized trace-logarithm homomorphism of Remark~\ref{rem:h1} takes a unit value on \(1+\varpi\), so it is a generator.

This generator is \(Q\)-invariant. Indeed, elements of \(S_n\) act on \(S_n^1\) by conjugation, and reduced trace is invariant under conjugation; elements of the Galois factor act by \(\Q_p\)-algebra automorphisms of \(D_n\), which also preserve reduced trace. Therefore \(Q\) acts trivially on \(\Hom_{\mathrm{cts}}(S_n^1,\Z_p)\). Since \(|Q|\) is prime to \(p\), it is invertible in \(\Z_p\), and the Lyndon--Hochschild--Serre restriction--extension sequence gives
\[
H^1_{\mathrm{cts}}(S;\Z_p)
\cong \Hom_{\mathrm{cts}}(S_n^1,\Z_p)^Q
\cong \Z_p.
\]
The same argument applies to both \(S=S_n\) and \(S=G_n^{\mathrm{fin}}\).
\end{proof}

\begin{theorem}[Poincar\'e duality]\label{thm:poincare-duality}
Assume \(p\) is odd and \(p>n+1\), and let \(S\) be either \(S_n\) or \(G_n^{\mathrm{fin}}\). Then:
\begin{enumerate}
\item \(H^{n^2}(S;\Q_p)\cong\Q_p\), and \(H^s(S;\Q_p)=0\) for \(s>n^2\).
\item The cup-product pairing
\[
H^s(S;\Q_p)\otimes_{\Q_p}H^{n^2-s}(S;\Q_p)
\longrightarrow H^{n^2}(S;\Q_p)\cong\Q_p
\]
is nondegenerate for every \(0\le s\le n^2\).
\item The Betti numbers are symmetric:
\[
\dim_{\Q_p}H^s(S;\Q_p)=\dim_{\Q_p}H^{n^2-s}(S;\Q_p).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
The Lie algebra \(\g_n=D_n\) is unimodular: for \(x\in D_n^0\) the operator \(\operatorname{ad}_x\) has trace zero because \(D_n^0\) is semisimple in characteristic zero, and a central element acts by zero. Poincar\'e duality for finite-dimensional unimodular Lie algebras gives a perfect pairing
\[
H^s(D_n;\Q_p)\otimes H^{n^2-s}(D_n;\Q_p)
\longrightarrow H^{n^2}(D_n;\Q_p)\cong\Q_p.
\]
The top degree \(n^2\) is obtained from the top exterior class of \(D_n^0\) in degree \(n^2-1\) and the center class \(\tau\) in degree \(1\).

By Proposition~\ref{prop:lazard-descent}, the same duality holds for \(S_n^1\), and the comparison is compatible with cup products. The finite quotient \(Q\) has order prime to \(p\); hence the Lyndon--Hochschild--Serre spectral sequence gives
\[
H^*(S;\Q_p)\cong H^*(S_n^1;\Q_p)^Q.
\]
By Corollary~\ref{cor:finite-action}, \(Q\) acts trivially on \(H^*(S_n^1;\Q_p)\), so the invariants are the whole cohomology algebra. Since this action is trivial, it preserves the top class and the cup product, so the Poincar\'e duality pairing descends to \(H^*(S;\Q_p)\). This proves all three assertions. (Alternatively, these assertions are general consequences of Poincar\'e duality for \(p\)-adic Lie groups \cite{Huber}.)
\end{proof}

\begin{theorem}[Twisted Poincar\'e duality]\label{thm:twisted-poincare}
Assume \(p\) is odd and \(p>n+1\), and let \(S\) be either \(S_n\) or \(G_n^{\mathrm{fin}}\). Let \(V\) be any finite-dimensional continuous \(\Q_p\)-representation of \(S\), and let \(V^\vee\) be the contragredient representation. Then for every \(0\le s\le n^2\),
\[
H^s(S;V)\cong H^{n^2-s}(S;V^\vee)^\vee .
\]
\end{theorem}

\begin{proof}
Let \(d=n^2=\dim_{\Q_p}D_n\). By Lemma~\ref{lem:analytic-finite}(2), choose an open subgroup of \(S\cap S_n^1\) on which \(V\) is analytic, and shrink it to a normal uniform open subgroup \(U\subset S\cap S_n^1\); then \(V|_U\) and \(V^\vee|_U\) are analytic. Put \(K=S/U\); this is a finite group. By Lazard's comparison and its naturality, we have \(K\)-equivariant isomorphisms
\[
H^s(U;V)\cong H^s(D_n;V),\qquad
H^s(U;V^\vee)\cong H^s(D_n;V^\vee)
\]
for all \(s\). The Lie algebra \(D_n\) is unimodular, so Lie-algebra Poincar\'e duality with coefficients gives a perfect pairing
\[
H^s(D_n;V)\otimes_{\Q_p}H^{d-s}(D_n;V^\vee)\longrightarrow
H^d(D_n;\Q_p)\cong\Q_p
\]
for every finite-dimensional \(D_n\)-module \(V\). This pairing is \(K\)-equivariant because conjugation and the evaluation pairing \(V\otimes V^\vee\to\Q_p\) are equivariant; every element of \(S\) acts on \(D_n\) by a \(\Q_p\)-algebra automorphism, hence by Lemma~\ref{lem:inner} the quotient \(K=S/U\) acts trivially on the top cohomology class. Thus, after identifying \(H^d(D_n;\Q_p)\cong\Q_p\), the target carries the trivial \(K\)-action. Since \(K\) is finite and \(\Q_p\) has characteristic zero, formation of \(K\)-invariants is exact and commutes with finite-dimensional duality (Lemma~\ref{lem:analytic-finite}(1)); hence passing to \(K\)-invariants gives a perfect pairing
\[
H^s(U;V)^K\otimes_{\Q_p}H^{d-s}(U;V^\vee)^K\longrightarrow\Q_p.
\]
Finally, the Lyndon--Hochschild--Serre spectral sequence with finite quotient \(K\) collapses by Lemma~\ref{lem:analytic-finite}(1), yielding \(H^s(S;V)\cong H^s(U;V)^K\) and \(H^s(S;V^\vee)\cong H^s(U;V^\vee)^K\). This gives the required isomorphism. (The same statement also follows from Huber's Poincar\'e duality \cite{Huber}.)
\end{proof}

\begin{theorem}[Open subgroups with arbitrary coefficients]\label{thm:open-subgroups}
Assume \(p\) is odd and \(p>n+1\). Let \(U\) be an open subgroup of \(S_n\) (respectively, of \(G_n^{\mathrm{fin}}\)), including the case \(U=S_n\) or \(U=G_n^{\mathrm{fin}}\).
\begin{enumerate}
\item For every \(s\ge0\),
\[
H^s(U;\Q_p)\cong H^s(D_n;\Q_p)\cong H^s(S_n;\Q_p).
\]
In particular, every open subgroup has Poincar\'e duality of formal dimension \(n^2\) with trivial orientation character and Poincar\'e series
\[
(1+t)\prod_{i=2}^{n}(1+t^{2i-1}).
\]
\item For every finite-dimensional continuous \(\Q_p\)-representation \(W\) of \(U\), with \(N=d\rho(1)|_{W^{D_n^0}}\),
\[
\begin{aligned}
H^s(U;W)\cong{}&
\bigl(H^s(D_n^0;\Q_p)\otimes_{\Q_p} W^U\bigr)\\
&\oplus
\bigl(H^{s-1}(D_n^0;\Q_p)\otimes_{\Q_p}
(\operatorname{coker}N|_{W^{D_n^0}})^U\bigr)
\qquad(s\ge0).
\end{aligned}
\]
If \(N\) is semisimple, this simplifies to
\[
H^s(U;W)\cong H^s(D_n;\Q_p)\otimes_{\Q_p} W^U
\qquad(s\ge0).
\]
More precisely, in the semisimple case the cup-product map
\[
H^*(U;\Q_p)\otimes_{\Q_p}W^U\longrightarrow H^*(U;W)
\]
is an isomorphism of graded \(H^*(U;\Q_p)\)-modules.
\end{enumerate}
\end{theorem}

\begin{proof}
Put \(U_1=U\cap S_n^1\). Then \(U_1\) is open in \(U\) and has Lie algebra \(D_n\); the quotient \(U/U_1\) is finite because \(S/S_n^1\) is finite. Moreover, \(U_1\) is \(p\)-torsion-free under \(p>n+1\), so Proposition~\ref{prop:lazard-descent} applies to \(U_1\). For trivial coefficients, taking \(V=\Q_p\) in Proposition~\ref{prop:lazard-descent}(2) gives
\[
H^*(U;\Q_p)\cong H^*(U_1;\Q_p)^{U/U_1}
\cong H^*(D_n;\Q_p)^{U/U_1}
=H^*(D_n;\Q_p),
\]
where we used Lemma~\ref{lem:analytic-finite}(1) for the finite quotient \(U/U_1\) and Lemma~\ref{lem:inner} (together with the fact that Galois elements act by \(\Q_p\)-algebra automorphisms, hence are inner by Skolem--Noether) to see that \(U/U_1\) acts trivially on \(H^*(D_n;\Q_p)\).

For (2), let \(W\) be a finite-dimensional continuous \(\Q_p\)-representation of \(U\), and let \(h=D_n^0\), \(N=d\rho(1)|_{W^h}\). Applying Proposition~\ref{prop:lazard-descent}(2) to \(U_1\) and taking \(U/U_1\)-invariants gives
\[
\begin{aligned}
H^*(U;W)
&\cong H^*(U_1;W)^{U/U_1}\\
&\cong
\Bigl(H^*(h;\Q_p)\otimes W^{U_1}\Bigr)^{U/U_1}
\oplus
\Bigl(H^{*-1}(h;\Q_p)\otimes(\operatorname{coker}N)^{U_1}\Bigr)^{U/U_1}.
\end{aligned}
\]
Here the isomorphisms of Proposition~\ref{prop:lazard-descent} are \(U/U_1\)-equivariant, and since \(U/U_1\) is finite and \(\Q_p\) has characteristic zero, taking invariants is exact and commutes with the tensor products. Each element of \(U\subseteq S_n\) acts on \(D_n\) by an inner automorphism \(\operatorname{Ad}_a\), and each element of the Galois factor acts by a \(\Q_p\)-algebra automorphism of \(D_n\), which is inner by Skolem--Noether. Hence \(U/U_1\) acts trivially on \(H^*(h;\Q_p)\) by Lemma~\ref{lem:inner}. Therefore
\[
H^*(U;W)\cong
\bigl(H^*(h;\Q_p)\otimes W^U\bigr)
\oplus
\bigl(H^{*-1}(h;\Q_p)\otimes(\operatorname{coker}N)^U\bigr),
\]
which is the asserted formula. If \(N\) is semisimple, then \(N\) commutes with the \(U\)-action (because \(1\in D_n\) is fixed by conjugation), so the decomposition
\[
W^h=\ker N\oplus\operatorname{im}N
\]
is \(U\)-stable. The projection \(W^h\to W^h/\operatorname{im}N\) therefore identifies \(\operatorname{coker}N\) with \(\ker N=W^{D_n}\) as a \(U\)-module. Moreover, every \(U\)-fixed vector has zero differentiated Lie-algebra action, so \(W^U=(\ker N)^U\); hence
\((\operatorname{coker}N)^U\cong(\ker N)^U=W^U\). Using \(H^s(h)\oplus H^{s-1}(h)=H^s(D_n;\Q_p)\) (Theorem~\ref{thm:twisted}(2)) gives the simplified formula. In this semisimple case the same splitting as in Theorem~\ref{thm:group-general}, passed through the finite quotient \(U/U_1\), shows that the cup-product map \(H^*(U;\Q_p)\otimes W^U\to H^*(U;W)\) is an isomorphism of graded \(H^*(U;\Q_p)\)-modules. The assertions about Poincar\'e duality in (1) follow from the algebra isomorphism \(H^*(U;\Q_p)\cong H^*(D_n;\Q_p)\) (which is compatible with cup products by Lazard's comparison) and Theorem~\ref{thm:poincare-duality}.
\end{proof}

Taking \(U=S_n\) or \(U=G_n^{\mathrm{fin}}\) in Theorem~\ref{thm:open-subgroups}(2) gives the general coefficient formula for the full stabilizer groups stated in Theorem~\ref{thm:general-coeff-intro}, including the non-semisimple case.

\begin{corollary}[Restriction to open subgroups]\label{cor:restriction}
Assume \(p\) is odd and \(p>n+1\), and let \(U\subseteq S\) be an open subgroup of \(S=S_n\) or \(G_n^{\mathrm{fin}}\). Under the identifications
\[
H^*(S;\Q_p)\cong H^*(D_n;\Q_p)\cong H^*(U;\Q_p),
\]
the restriction map
\[
\operatorname{res}\colon H^*(S;\Q_p)\longrightarrow H^*(U;\Q_p)
\]
is an isomorphism. More generally, if \(V\) is a finite-dimensional continuous representation of \(S\) with \(N=d\rho(1)|_{V^{D_n^0}}\) semisimple, then under
\[
H^*(S;V)\cong H^*(S;\Q_p)\otimes V^S,\qquad
H^*(U;V|_U)\cong H^*(S;\Q_p)\otimes V^U,
\]
the restriction map is \(\mathrm{id}\otimes \mathrm{incl}\), where \(\mathrm{incl}\colon V^S\hookrightarrow V^U\) is the inclusion of invariants.
\end{corollary}

\begin{proof}
Both identifications arise from Lazard's comparison with the same \(\Q_p\)-Lie algebra \(D_n\), and Lazard's comparison is natural for the inclusion of the corresponding uniform open subgroups. The inclusion \(U\subset S\) induces the identity on the Lie algebra \(D_n\), hence the induced map on Lie algebra cohomology is the identity. The finite quotients occurring in the two comparisons act trivially on the cohomology of \(D_n\) by Lemma~\ref{lem:inner}, so passing to invariants does not change the map. The coefficient statement follows similarly from Theorem~\ref{thm:open-subgroups}(2) and naturality of the cup-product isomorphism when \(N\) is semisimple.
\end{proof}

\begin{corollary}[Height one]\label{cor:n1}
For odd \(p\), the formulas above extend to \(n=1\). In that case \(D_1=\Q_p\), \(D_1^0=0\), \(S_1=\Z_p^\times\), and
\[
H^s(S_1;\Q_p)\cong
\begin{cases}
\Q_p,&s=0,1,\\
0,&s\ge2,
\end{cases}
\qquad
H^*(S_1;\Q_p)\cong\Lambda(\tau),\quad |\tau|=1.
\]
The Poincar\'e polynomial is \(1+t\), the cohomology algebra is a Poincar\'e duality algebra of formal dimension \(1\), and for every nontrivial continuous character \(\chi\colon S_1\to\Z_p^\times\),
\[
H^s(S_1;\Q_p[\chi])=0\qquad\text{for all }s\ge0.
\]
Moreover, every open subgroup \(U\subset S_1\) satisfies \(H^*(U;\Q_p)\cong\Lambda(\tau)\). For every finite-dimensional continuous \(\Q_p\)-representation \(W\) of \(U\), with \(N=d\rho(1)\colon W\to W\),
\[
H^s(U;W)\cong
\begin{cases}
W^U,&s=0,\\
(\operatorname{coker}N)^U,&s=1,\\
0,&s\ge2.
\end{cases}
\]
In particular, if \(N\) is semisimple, then \(H^*(U;W)\cong H^*(U;\Q_p)\otimes W^U\).
\end{corollary}

\begin{proof}
Here \(S_1=\Z_p^\times=\mu_{p-1}\times(1+p\Z_p)\). The finite group \(\mu_{p-1}\) has order prime to \(p\), so its positive-degree \(\Q_p\)-cohomology vanishes. For odd \(p\), the \(p\)-adic logarithm gives an isomorphism \(1+p\Z_p\xrightarrow{\sim}p\Z_p\), and division by \(p\) identifies this with \(\Z_p\); moreover, \(1+p\Z_p\) is one-dimensional \(p\)-adic analytic with Lie algebra \(D_1=\Q_p\), hence
\(H^*(1+p\Z_p;\Q_p)\cong H^*(\Q_p;\Q_p)=\Lambda(\tau)\) with \(|\tau|=1\), and the finite group action is trivial. Here \(D_1^0=0\) is the zero Lie algebra (semisimple by convention), so the stated formula is the case \(D_1^0=0\) of Theorem~\ref{thm:open-subgroups}(2); equivalently, it follows directly from \(S_1^1=1+p\Z_p\cong\Z_p\). If \(N\) is semisimple, then \(\operatorname{coker}N\cong\ker N\) and \((\ker N)^U=W^U\), giving the simplified formula.

For a nontrivial continuous character \(\chi\colon S_1\to\Z_p^\times\), the one-dimensional module \(W=\Q_p[\chi]\) has \(W^{S_1}=0\) and \(N=d\chi(1)\) is scalar, hence semisimple. If \(N\neq0\), then \(\operatorname{coker}N=0\); if \(N=0\), then \(\operatorname{coker}N=W\), whose \(S_1\)-invariants vanish because \(\chi\) is nontrivial. Thus all cohomology groups vanish by the displayed formula. Any open subgroup of \(\Z_p^\times\) contains an open subgroup of \(1+p\Z_p\) and has the same one-dimensional \(\Q_p\)-Lie algebra \(\Q_p\), so its trivial-coefficient computation is the same; the coefficient formula above follows from Theorem~\ref{thm:open-subgroups}(2).
\end{proof}

\section{Remarks on Picard groups and the descent spectral sequence}\label{sec:remarks}

The algebraic Picard group of the \(K(n)\)-local stable category, whose comparison map was introduced by Hopkins--Mahowald--Sadofsky \cite{HMS}, has been computed by Barthel--Schlank--Stapleton--Weinstein. For odd \(p\) and \(n\ge2\), \cite[Theorem A]{BSSW} gives
\[
\Pic^{\mathrm{alg}}_{n,p}\cong \Z_p^2\oplus \Z/(2p^n-2).
\]
Moreover, if \(2p-2>\max\{n^2-1,2n\}\), the comparison map is an isomorphism \cite[Proposition~2.2.7]{BSSW}, and the group is generated by the images of \(\Sigma\mathbb S_{K(n)}\) and \(\mathbb S_{K(n)}[\det]^{\otimes(p-1)}\) \cite[Corollary~2.4.4]{BSSW}. These are statements about the algebraic and topological Picard groups; they are not consequences of the rational cohomology computation with trivial coefficients in this paper.

Likewise, the descent spectral sequence for a \(K(n)\)-local spectrum \(X\) has
\[
E_2^{s,t}=H^s\bigl(G_n^{\mathrm{fin}};(E_n)_tX\bigr)\Longrightarrow \pi_{t-s}(L_{K(n)}X),
\]
with coefficients in the graded Lubin--Tate ring \(\pi_*(E_n)\cong A_n[u^{\pm1}]\), \(A_n\cong W(\overline{\F}_p)[[u_1,\dots,u_{n-1}]]\). The computations in the present paper concern finite-dimensional \(\Q_p\)-coefficients for the strict and finite Galois extensions; they do not determine these integral \(A_n\)-coefficient groups or the homotopy groups of \(K(n)\)-local spheres. The rationalization of the \(K(n)\)-local sphere with its full \(E_n\)-coefficients has been treated separately in \cite{BSSWR}.

\end{document}